\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath}
\usepackage{stix2}
\usepackage[scale=0.9]{tgheros}

\usepackage[svgnames]{xcolor}
\definecolor{rule}{gray}{0.55}
\definecolor{boxbg}{gray}{0.955}
\definecolor{boxrule}{gray}{0.62}
\definecolor{fictionrule}{RGB}{90,108,138}
\definecolor{statusbg}{RGB}{242,246,250}
\definecolor{accent}{RGB}{40,70,120}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathmorphing,fit,backgrounds}
\usepackage{amsthm}

\usepackage[english]{babel}
\usepackage[paperwidth=170mm,paperheight=240mm,textwidth=122mm,
            top=22mm,bottom=26mm,headsep=6mm]{geometry}
\usepackage{microtype,graphicx,booktabs,array,longtable}
\usepackage{float,enumitem,fancyhdr,needspace,framed,caption,placeins}
\usepackage{csquotes}
\usepackage[authoryear,round]{natbib}
\setcitestyle{aysep={}}
\usepackage{titlesec,hyperref,xurl}
\hypersetup{colorlinks=true,linkcolor=black,urlcolor=accent,citecolor=black,
            pdftitle={Periodic approximate equilibria in n-player quitting games},
            pdfauthor={Willem M. Otte},pdfcreator={},pdfborder={0 0 0}}

\setlist[itemize]{leftmargin=1.2em,itemsep=0.2\baselineskip,topsep=0.3\baselineskip,parsep=0pt}
\setlist[enumerate]{leftmargin=1.5em,itemsep=0.2\baselineskip,topsep=0.3\baselineskip,parsep=0pt}
\titleformat{\section}{\large\bfseries}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{2\baselineskip}{.6\baselineskip}
\titlespacing*{\subsection}{0pt}{1.3\baselineskip}{.4\baselineskip}
\newtheoremstyle{paperplain}{.7\baselineskip}{.7\baselineskip}{\itshape}{0pt}
  {\bfseries}{.}{.5em}{}
\newtheoremstyle{paperdefinition}{.7\baselineskip}{.7\baselineskip}{}{0pt}
  {\bfseries}{.}{.5em}{}
\theoremstyle{paperplain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{paperdefinition}

\newenvironment{aside}[1][]
  {\par\vskip 0.6\baselineskip
   \if\relax\detokenize{#1}\relax\else\needspace{5\baselineskip}\fi
   \MakeFramed{\advance\hsize-2.0em \FrameRestore}%
   \small\setlength{\parindent}{0pt}\setlength{\parskip}{0.45\baselineskip}%
   \setlist{topsep=0.2\baselineskip,partopsep=0pt,parsep=0pt,itemsep=0pt}%
   \if\relax\detokenize{#1}\relax\else{\sffamily\bfseries #1}\par\nobreak\fi}
  {\endMakeFramed\par\vskip 0.5\baselineskip}

\theoremstyle{paperplain}
\newtheorem*{stable}{Lemma S}
\newtheorem*{away}{Lemma A}
\newcommand{\norm}[1]{\lVert#1\rVert_\infty}
\newcommand{\lead}[1]{\par\addvspace{.65\baselineskip}\needspace{3\baselineskip}\noindent\textbf{#1}\enspace\ignorespaces}
\begin{document}
\noindent{\raggedright\LARGE\bfseries Periodic approximate equilibria\\
in $n$-player quitting games\par}
\vspace{1.1\baselineskip}
\noindent{\raggedright Willem M. Otte\par}
\vspace{.45\baselineskip}
{\footnotesize\raggedright\setlength{\parindent}{0pt}\setlength{\parskip}{1pt}
Department of Pediatric Neurology, UMC Utrecht Brain Center,
University Medical Center Utrecht and Utrecht University, Utrecht, The
Netherlands, \href{mailto:w.m.otte@umcutrecht.nl}{w.m.otte@umcutrecht.nl}\par}
\vspace{1.1\baselineskip}
\begin{aside}[Abstract]
Every quitting game with finitely many players has, for each $\varepsilon>0$, an ordinary $\varepsilon$-equilibrium in independent strategies, and periodic strategies suffice.

Suppose one player were certain to quit at the first date, and the rest to wait. The others' play at the second date may make this player prefer to wait too, though play as prescribed never reaches that date. So we track both the prescribed payoff and each player's best payoff from deviating.

Assume, for contradiction, that at each profile some player could gain at least a fixed positive amount by deviating. With these two payoffs we measure the `error' in achieving given continuation payoffs. With an extra date prepended, they are reached only if everyone waits at the new date, while a deviator needs only the others to wait. Accounting for this difference gives an error that strictly decreases whenever the prepended date is played as a 1-stage Nash equilibrium with positive probability of quitting.

At a minimum of this error it may be optimal for all players to wait. Using the Brouwer degree one can follow collections of 1-stage Nash equilibria as the desired continuation payoffs vary. Take paths from a chosen minimum to continuation payoffs at which some player is willing to quit, and let $b$ be the infimum of the maximum error along such a path. By the strict decrease, all paths would cross a common boundary set at every point of which the error exceeds $b$. This contradiction establishes existence.

Merging consecutive dates shortens the period. Only a new tie can alter who quits first, and if one player deviates, the earliest stop among the other players still falls on one of the first two intended stopping dates. Thus for payoffs in $[0,1]$, whatever the number of players, a period of at most $\lfloor16/\varepsilon\rfloor+1$ suffices. Conversely, for any fixed $n\ge3$ some games require a period of order $1/\varepsilon$. They pay a large reward for a well-timed tie, and over a short period these rewards cannot be denied unless the payoffs add up to more than the game can pay.

In one fixed 2-person game, player 2 wins by quitting on the same date as player 1. Player 1 must then spread their quitting probability over many dates to make a tie less likely, and when payoffs are averaged, player 2 can exploit the delay by waiting. The least horizon $T_0$ such that some profile is an $\varepsilon$-equilibrium for all averages of length $T\ge T_0$ is of order $1/\varepsilon^2$, attained by a profile of period 1.
\end{aside}
\clearpage
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section*{The game and the results}
\addcontentsline{toc}{section}{The game and the results}
At each date each of a finite number of players decides independently whether to quit or continue. As soon as one or more players quit, the game ends. Each player then receives a payoff depending only on which set of players quit at that date, and not, for example, on whether it was the first date or the 100th.\footnote{The author used Gemini (Google) and Claude (Anthropic) for brainstorming, text condensation and proof validation. Theorems~1 to~3, the uniformity corollary and the bounded case of the finite search in section~6 are formalized in Lean~4 at \url{https://github.com/wmotte/n_player_quitting_games_lean}, where the mod-2 degree of section~3 enters as a hypothesis with properties 1 to~4. The rational rate in the stationary search and the extension to several quitting actions are not.}

Let $I=\{1,\ldots,n\}$, where $n\ge2$.  A quitting game $G$ specifies a vector $r(S)\in\mathbb R^n$ of payoffs to the players, for each $S\subseteq I$. The first non-empty set $S$ of players to quit simultaneously determines the vector of payoffs $r(S)$. If no player ever quits, the payoff vector is $r(\varnothing)$.\footnote{In the model considered by \citet[p.~266]{SV01} perpetual waiting pays zero. Following \citet[Definition~2.1, 737]{AKRS24} we treat this payoff as an additional parameter of the game.}

An ordinary $\varepsilon$-equilibrium is a collection of independent behavioural strategies for the players, such that no player can increase their expected payoff by more than $\varepsilon$ by changing their strategy unilaterally. Throughout we shall take expectations from date 1 onwards. A deviating player may use any strategy, depending on past history, and in particular may wait indefinitely.

Let $u_i(t)$ denote the probability that player $i$ quits at date $t$, given that no player has quit previously. A collection of strategies has period $\ell$ if $u(t+\ell)=u(t)$ for all $t\ge1$. Stationary strategies have period 1. With period 3, for example, the probabilities of quitting at date 1 recur at dates 4, 7, and so on, although the game may already end at date 1.

Let $p_G(\varepsilon)$ denote the minimum period of an ordinary $\varepsilon$-equilibrium, or $+\infty$ if no periodic one exists. Let $W$ be the maximum range of payoffs to any one player over all outcomes in which at least one player quits,
\[
 W=\max_{i\in I}\left(\max_{S\ne\varnothing} r_i(S)-
                            \min_{S\ne\varnothing} r_i(S)\right).
\]

\begin{theorem}[Existence and period]\label{thm:period}
Put $B_n=4\min\{n,4\}$. For every $\varepsilon>0$,
\[
 p_G(\varepsilon)\le \left\lfloor\frac{B_n W}{\varepsilon}\right\rfloor+1.
\]
We can choose the profile so that play reaches each repetition
with positive probability.

If $r_i(\{j\})\le r_i(\{i\})$ for some pair $i\ne j$, there is also
an $\varepsilon$-equilibrium with bounded private stopping dates.
If no such pair exists, there is an exact stationary equilibrium.
\end{theorem}

Each player has a private stopping date, namely the date at which that player would quit if no other player quit earlier. If all players plan to quit by some finite date we shall call the profile bounded. Some opponent of a deviator will stop the game, which explains why we consider only $W$, rather than the range over all possible outcomes, including $r(\varnothing)$. In section~4 we allow a small positive probability of surviving each repetition of the period. So in general a bounded profile and its associated periodic profile will be different.

\subsection*{How short can the period be?}
With two players a period of length one is always sufficient. Set each player's payoff at each visit to the decision state to be zero, and send the game to an absorbing state paying $r(S)-r(\varnothing)$ per stage if $S$ stops. Then the limiting average payoff is just the original payoff minus $r(\varnothing)$. Existence of stationary $\varepsilon$-equilibria for such recursive games with one nonabsorbing state is established by \citet[Theorem~3.1, 1019]{ftv1996}. A direct argument is also given by \citet[p.~367]{SV02}.

With three players period one no longer suffices. \citet[Theorems~3.2 and~3.3]{FTV97} exhibit a 3-player game with no stationary $\varepsilon$-equilibria, for all sufficiently small $\varepsilon$, although there is an equilibrium of period 3. \citet[pp.~370--371]{SV02} exhibit a 4-player game with minimum period 2, for all sufficiently small $\varepsilon$. \citet[Theorem~2.2, 295]{Solan2001} exhibits a fixed 3-player game in which the minimum period tends to infinity as $\varepsilon$ tends to zero.

To obtain an upper bound applicable to all games we must fix the scale of payoffs. Let $P_n(\varepsilon)$ denote the maximum of $p_G(\varepsilon)$ over all games with all payoffs in $[0,1]$. By Theorem~\ref{thm:period}, the possible values of this minimum form a non-empty finite set of positive integers.

\begin{theorem}[Worst-case period]\label{thm:lower}
For $n\ge3$ and $0<\varepsilon\le1/(2000n)$,
\[
 \frac{1}{2\cdot10^6\varepsilon}<P_n(\varepsilon)
 \le \left\lfloor\frac{B_n}{\varepsilon}\right\rfloor+1.
\]
\end{theorem}

The upper bound applies to every positive tolerance. The lower bound requires selection of the game after the tolerance has been specified, and the admissible tolerances depend on $n$. For $n\ge4$ neither coefficient depends on $n$. In particular the asymptotic coefficient
\[
 C_n=\limsup_{\varepsilon\downarrow0}\varepsilon P_n(\varepsilon)
 \quad\text{satisfies}\quad
 \frac{1}{2\cdot10^6}\le C_n\le16\qquad(n\ge3).
\]
So $C_n$ is of order 1 as the number of players increases. The same bounds apply to the lower limit.

Section~6 exhibits one profile which works for the original game and for all sufficiently long averages. A horizon of order $1/\varepsilon^2$ suffices, and in a single fixed 2-player game it can be necessary.

\subsection*{Earlier results}
Quitting games fall into the class of stochastic games defined by \citet{shapley1953}. There is only one state in which the players still act, and once someone quits, the payoff is fixed. In the Big Match of \citet{blackwellferguson1968} only one player can cause absorption. The larger class of two-player zero-sum games with one nonabsorbing state was considered by \citet[p.~724]{kohlberg1974}, and existence of limiting average $\varepsilon$-equilibria for two-player absorbing games with general payoffs was proved by \citet[p.~296]{vriezethuijsman1989}. Existence of equilibrium payoffs for all finite two-player stochastic games was proved by Vieille in two papers: a reduction \citep[Theorem~4, 59]{vieille2000i} and a result for positive absorbing recursive games \citep[Theorem~2, 95]{vieille2000ii}.

Existence of $\varepsilon$-equilibria for all 3-player absorbing games, and hence for all 3-player quitting games, was established by \citet[Theorem~3.3]{Solan1999}. Provided perpetual waiting pays zero, no player can receive more than 1 by quitting, and each player receives 1 on quitting alone, \citet[Theorem~1.2]{SV01} showed existence of cyclic subgame-perfect $\varepsilon$-equilibria, for any number of players.

\citet[Theorem~2.3]{solanvieille2002correlated} showed existence of an autonomous correlated equilibrium payoff in every finite stochastic game, with each player receiving a private signal. For arbitrary quitting games in which all players observe a public random signal, \citet[Theorems~1 and~2]{SS20} established existence, and under a condition on an associated linear complementarity problem they obtained ordinary $\varepsilon$-equilibria. Theorem~\ref{thm:period} answers the question posed by \citet[p.~738]{AKRS24}: independent randomisation always suffices in quitting games.  The question of subgame-perfect equilibrium payoffs in \citet[pp.~5--6]{AKRS26} asks for incentives after every history.

Two papers are particularly relevant to our methods. Under hypotheses ruling out 2 special types of equilibria, \citet[Theorem~2.1]{Simon2012} relates approximate equilibria to cycles consisting of approximate 1-stage equilibria. \citet[Theorem~B.1]{Degree} establish existence of stationary approximate equilibria, provided a certain condition holds on the payoffs if one player quits alone.\footnote{Namely, that the singleton matrix $R$ with entries $r_i(\{j\})-r_i(\{i\})$ has property $R_0$, that is, $x\mapsto\min(x,Rx)$ has only the origin as zero, and the degree of this map at the origin is not equal to 1. The minimum is taken coordinatewise.} We shall make considerable use of degree to classify various types of 1-stage equilibria by their payoffs, and impose no restriction on the singleton matrix.

\subsection*{Why keep two payoffs?}
Suppose there are 2 players, that player 1 should quit at date 1, and player 2 should wait. Suppose further that player 1 receives 0 for quitting alone, 1 if player 2 alone quits, and 0 otherwise. Then the payoff prescribed to player 1 is 0.

There are 2 possibilities as to what player 2 should do. Player 2 may quit at date 2, in which case player 1 can obtain 1 by waiting at both dates 1 and 2. Or player 2 may wait indefinitely, in which case player 1 can obtain at most 0. In either case the 2 players' behaviour is identical. Only the best response values differ.

With any profile we associate 2 vectors: $c$, the vector of payoffs prescribed by the profile, and $Z$, the vector of best response values. Our aim is to make $Z_i-c_i$ small for every player simultaneously. Section~1 describes how these vectors change when a date is prepended to the game, and section~2 expresses this as a function of a desired vector $D$ of continuation payoffs. If no appropriate equilibria exist, then this function must decrease whenever we prepend a date and play a 1-stage equilibrium in which some player might quit. Section~3 shows that this is impossible, even though all players may wish to wait. The length of period is discussed in sections~4 and~5.

\section{Payoffs and responses}
\subsection{Private dates}
As remarked by \citet[\S6, 449--450]{RSV01}, randomising at each date can be thought of as making an initial random choice of a stopping time. The only decision a player needs to make in advance in a quitting game is the date to stop.

If the game is still going at date $t$, all players know the history up to that date, namely that all players waited at all earlier dates. So each player can make all their randomisations in advance, and record the first date, if any, at which their strategy calls for quitting. If the player intends never to quit this will be $\infty$. These dates will be independent.

Conversely, given a distribution for a private date $\tau_i$, we can recover the probability of quitting $\Pr(\tau_i=t\mid\tau_i\ge t)$ whenever this is defined. Once the probability that the private date has not yet passed is zero it does not matter what instructions the player follows subsequently. Similarly for a deviating player. So it suffices to consider fixed dates to quit, including $\infty$, since a random date gives an average of the corresponding payoffs. For one player there are only 2 possibilities: quit immediately, or never quit.

\subsection{When one player quits alone}
Subtract $r_i(\{i\})$ from all payoffs to player $i$, including the payoff when nobody quits. Divide all entries by the maximum of 1 and the maximum modulus of any entry. All gains are scaled by the same positive constant. In these units let $R^j=r(\{j\})$ and $J_{ij}=r_i(\{i,j\})$ for $i\ne j$. So $R_i^j$ is $i$'s payoff if $j$ quits alone, measured in units such that $i$'s payoff for quitting alone is 0.

Suppose only player $j$ may quit, with constant probability $0<u\le1$. If $i\ne j$ intends to quit at date $t$, then either $j$ has already quit, or $i$ faces a probability $u$ of a tie at $t$. So $i$ earns $R_i^j$ by waiting indefinitely and
\[
 (1-(1-u)^{t-1})R_i^j+(1-u)^{t-1}uJ_{ij}
 \le \max\{R_i^j,uJ_{ij}\}
\]
by quitting at $t$.

Assume first that every $R_i^j$ with $i\ne j$ is positive. If also all $r_i(\varnothing)\ge0$, then waiting indefinitely is an equilibrium. Otherwise choose $j$ such that $r_j(\varnothing)<0$. Let only $j$ quit, with constant probability $0<u<1$, sufficiently small that $uJ_{ij}\le R_i^j$ for all $i\ne j$. Then by the formula above no other player can gain by deviating, and $j$ gets 0, which is the best $j$ can do.

\subsection{Adding a date at the start}
So we may assume $R_i^j\le0$ for some $i\ne j$. We shall first establish existence subject to the additional requirement that all private dates be bounded. A deviating player, by contrast, may wait as long as they wish.

Given such a profile, write $c_i$ for player $i$'s payoff and $Z_i$ for the supremum of the payoffs to $i$ from any unilateral deviation. Write $K$ for the closure of the set of all such pairs $(c,Z)$.\footnote{An alternative limit concept for quitting games, recording the probabilities of each terminal outcome along a time scale given by the accumulated probability of absorption, is used by \citet[Definition~4.1, 741]{AKRS24}. Here we keep only the two payoff vectors.} This set is nonempty since everyone can quit at date one. It is compact in $[-1,1]^{2n}$ and we always have $Z_i\ge c_i$. We do not require that a limit pair itself come from a profile, merely that it be approximated by the pairs of actual profiles.

Let $\mu$ denote the minimum, over $K$, of the maximum gain to any player on deviating, and let $a_i$ denote the minimum, over $K$, of the best response value of player $i$. Thus
\[
  \mu=\min_{(c,Z)\in K}\max_{i\in I}(Z_i-c_i),\qquad
  a_i=\min_{(c,Z)\in K} Z_i.
\]
If $\mu=0$ then any profile sufficiently close to a point attaining this minimum will satisfy all the required approximations. So, for contradiction, assume $\mu>0$.

Suppose we prepend a date to the game, and that the probabilities of quitting at this date are given by $p\in[0,1]^n$. Let $\pi$ be the probability that all players wait. Let $U_i$ denote the maximum probability, subject to $i$ waiting at date 1, that play reaches the original profile. Then
\[
 \pi=\prod_{k\in I}(1-p_k),\qquad
 h=1-\pi,\qquad
 U_i=\prod_{j\in I\setminus\{i\}}(1-p_j).
\]
Let $Q_i(p)$ denote $i$'s expected payoff from quitting at date~$1$, and $A_i(p)$ the unconditional contribution to $i$'s payoff from other players quitting, if $i$ waits. Let $W_i(D,p)=A_i(p)+U_iD_i$ be the payoff to $i$ from waiting, with continuation vector $D\in[-1,1]^n$. Then the pair $(c',Z')$ corresponding to the profile starting one date earlier satisfies
\begin{equation}
 c'_i=p_i Q_i(p)+(1-p_i)W_i(c,p),\qquad Z'_i=\max\{Q_i(p),W_i(Z,p)\}.
\end{equation}
The first equation follows by taking the expectation over $i$'s 2 possible actions, weighted by their prescribed probabilities. The second follows because $i$ can choose the better action, and then, if play continues after date 1, optimise again. Note that prepending a date preserves boundedness. It follows from continuity of the expressions in (1) that they also map $K$ into $K$. Note that even if $p_i=1$, a deviator can wait at date~$1$, and then, on the event, of probability $U_i$, that all $n-1$ opponents wait, obtain a payoff arbitrarily close to $Z_i$.

\subsection{A restriction on play by a single quitter}
The above calculation for a single quitter was performed assuming an infinite number of dates. However we need its consequences for the bounded profiles comprising $K$.

Fix $j\in I$ and $0<u\le1$. Consider the profile in which $j$ uses the solo strategy for the first $N$ dates, and thereafter follows an arbitrary bounded profile. For $i\ne j$, compared with infinite repetition, this changes all returns, including the prescribed payoff, by at most $2(1-u)^N$, since $j$ must survive the first $N$ dates for the subsequent profile to be relevant. Letting $N\to\infty$ and then $u\downarrow0$ shows that $a_i\le\max\{0,R_i^j\}$ for all $i\ne j$.

We will call a player $j$ \emph{low} if $a_j\le0$. For such a player we can find a bounded profile such that even the best response pays at most an arbitrarily small positive amount. By the assumption $R_i^j\le0$ made above, there is at least one low player.

Let a low player $j$ be the only player who ever quits, at some fixed positive rate. Then some other player must prefer to quit at date 1, rather than wait for $j$ to quit alone. That is, for every low $j$,
\begin{equation}
  \max_{i\in I\setminus\{j\}}(uJ_{ij}-R^j_i)>0\qquad(0\le u\le 1).
\end{equation}
At $u=0$ this just says that some player other than $j$ receives a negative return if $j$ alone quits. To establish (2), suppose it fails. Choose any $\varepsilon\in(0,\mu)$ and select $u\in(0,1]$ (by continuity, a small positive $u$ if the failure is at $u=0$) such that $\max_{i\ne j}(uJ_{ij}-R^j_i)_+<\varepsilon/2$. Follow this by a bounded profile with $Z_j<\varepsilon/2$. Then for every $i\ne j$ the maximum gain on deviating is at most $(uJ_{ij}-R^j_i)_++4(1-u)^N$.

The position is different for $j$. By waiting through the first $N$ dates $j$ ensures reaching the subsequent profile, which is why we selected it using $Z_j$. Quitting before date $N+1$ gains $j$ nothing, so $j$ can obtain at most $\max\{0,Z_j\}<\varepsilon/2$. On the other hand the prescribed payoff of $j$ has absolute value at most $(1-u)^N$. Choosing $N$ such that $4(1-u)^N<\varepsilon/2$ shows that every player gains strictly less than $\varepsilon<\mu$, contradicting the definition of $\mu$.

\section{A decreasing measure of error}
\subsection{The range of continuation payoffs}
Following \citet[\S2.1, 269]{SV01}, fix a proposed continuation payoff $D$. In the one-stage game joint continuation pays $D$ and each nonempty quitting set $S$ pays $r(S)$. The correspondence taking $D$ to the set of equilibrium payoffs of this one-stage game is considered by \citet[p.~292]{Solan2001}. Approximate one-stage equilibria are also admitted by \citet[pp.~15--16]{simon2007}. See \citet[\S5.3, 351--352]{GS13} for discussion of how far one can iterate such a correspondence. Here we ask how closely actual strategies in the quitting game can approximate the promise $D$.

The number $a_i$ is a lower bound on $i$'s best response value. So if $a_i>0$, a bounded profile delivering $i$ less than $a_i$ would allow a profitable deviation, and we impose this lower bound on $D_i$ for such $i$. For low players we allow the full interval, including negative returns.

Let $B=\prod_{i\in I}B_i\subset[-1,1]^n$, where $B_i=[-1,1]$ for low players and $B_i=[a_i,1]$ otherwise. This is a compact convex product of intervals. Also, for each low $j$, $R^j\in B$, since $a_i>0$ implies $i\ne j$ and $R^j_i\ge a_i$. For rates $p$ and continuation $D\in B$, the 1-date return $Y=Y(D,p)$ satisfies
\[
 Y=\pi D+\sum_{\varnothing\ne S\subseteq I}\Pr_p(S)r(S),\qquad
 Y_i=p_iQ_i(p)+(1-p_i)W_i(D,p).
\]
Then at a Nash equilibrium of this game we have $Y_i=\max\{Q_i(p),W_i(D,p)\}$, and $Y\in B$. To see the last inclusion, note that by convexity $Y\in[-1,1]^n$, and for $i$ such that $a_i>0$, applying (1) to a state attaining $a_i$ in row $i$ and using monotonicity in $D_i\ge a_i$ we see that $Y_i\ge a_i$. We will say that the step is \emph{active} if $h>0$. The \emph{idle} step has $p=0$ and hence $Y=D$.

\subsection{Why weight the deviation error?}
For a pair $(c,Z)$ to approximate $D$, we want the prescribed payoff $c_i$ close to $D_i$, while $Z_i$ need only be less than or equal to $D_i$ plus a small tolerance $e$. If we add one date and play a Nash equilibrium with continuation $D$, then the error in the first coordinate is multiplied by $\pi$. The error in the second coordinate is multiplied by at most $U_i$, since a deviator can always wait. If only $i$ may quit then $\pi<1$ but $U_i=1$.

In the last case $Y=(1-p_i)D+p_iR^i$ moves towards $R^i$, so the second error gets less weight as the proposed return approaches $R^i$. This movement is strict unless $D=R^i$. As we shall see, (2) rules out precisely this possibility.

Fix $0<e<\min(1,\mu)$. For $i\in I$ and $D\in[-1,1]^n$ let $d_i(D)=\norm{D-R^i}\in[0,2]$ and $w_i(D)=3+d_i(D)\in[3,5]$. For $D\in B$ define
\[
 L(D)=\min_{(c,Z)\in K}\sum_{i\in I}\Bigl(|c_i-D_i|+
               w_i(D)(Z_i-D_i-e)_+\Bigr).
\]
Here $x_+=\max(x,0)$. Since for each point of $K$ there is some $i$ such that $Z_i-c_i\ge\mu$, it follows from the triangle inequality that the contribution of that player alone is at least $\mu-e$. So $L(D)\ge\mu-e>0$. Since $K$ is compact it follows that $L$ is continuous.

\subsection{Every active Nash step lowers the error}
For any rates $p\in[0,1]^n$ and corresponding $Y$, the total probability mass outside the event that all players survive and the singleton outcome $\{i\}$ is $m_i=1-U_i$. Since $r(\{i\})-R^i=0$ and $\norm{r(S)-R^i}\le 2$,
\begin{equation}
 d_i(Y)\le\pi d_i(D)+2m_i,\qquad
 U_iw_i(Y)\le w_i(D)-m_i-hd_i(D).
\end{equation}
The reason for taking the constant as 3 in the definition of $w_i$ is as follows. Multiply the first inequality by $U_i$, and add $3U_i$. Then the term $2U_im_i$ costs at most $2m_i$, while $3U_i=3-3m_i$ saves $3m_i$, so there is a net decrease of at least $m_i$, in addition to $h d_i(D)$.

At an active Nash step, $U_iw_i(Y)<w_i(D)$ for every $i\in I$. Equality would
require $m_i=0$ (so only $i$ quits, at rate $u=p_i>0$) and $d_i(D)=0$ (so
$D=R^i$, making $D_i=0\in B_i$ and thus $i$ low). The Nash waiting
inequalities $W_k(R^i,p)\ge Q_k(p)$ for all $k\ne i$ would then read
$R^i_k\ge uJ_{ki}$, contradicting (2). Prepending the active Nash step to a
minimising state $(c,Z)\in K$ for $L(D)$ scales each $|c_i-D_i|$ by $\pi<1$.
Because $Y_i\ge Q_i(p)$ and $Y_i\ge W_i(D,p)$,
\[
 (Z'_i-Y_i-e)_+\le\bigl(U_i(Z_i-D_i)-e\bigr)_+\le U_i(Z_i-D_i-e)_+.
\]
Since every positive term in the sum strictly decreases, we have $L(Y)<L(D)$. This applies in particular if $\pi=0$.

\subsection{When a player is nearly indifferent}
If the opponents all wait, player $j$ may quit immediately, receiving 0, or continue and receive $D_j$. If any coordinate is negative there can be no idle equilibrium, but at a coordinate equal to 0 idling may still be an equilibrium. So close to this boundary we would like to lower $L$, without assuming that the added date is itself an equilibrium.

\lead{Boundary estimate.}
Write $T=\{D\in B:\min_{i\in I}D_i\le0\}$. There exist $\eta,\delta>0$ such that every $D\in B$ with $D\ge0$ and $\min_{i\in I}D_i\le\eta$ has a continuous path in $B$ to $T$ with $L$ strictly below $L(D)$ after departure, ending at value at most $L(D)-\delta$.

The idea is that a player with a small $D_j$ should quit with a small probability $s$, thus lowering the proposed return $D_j$ by $sD_j$. The tolerance $e$ can absorb the other players' incentives to join.

Let $\eta$ be strictly less than every positive floor $a_i$. Let $j$ be a minimising coordinate, which is necessarily low. Take the segment $Y_s=(1-s)D+sR^j\in B$ for $0<s\le e/2$, with $p_j=s$ and $p_i=0$ for $i\ne j$. Note that this step need not be an equilibrium. From (2) at $u=0$ we see that $\beta=\min_{j\text{ low}}\max_{i\ne j}(-R^j_i)>0$. Also $d_j(D)\ge\beta$, since $D\ge 0$. So from (3) we get $w_i(D)-U_iw_i(Y_s)\ge s\min(1,\beta)$ for every $i\in I$. Also for $i\ne j$, $(Y_s)_i=W_i(D,p)\ge-s$ and $Q_i=sJ_{ij}\le s\le(Y_s)_i+e$, so the same positive-part bound holds. Finally for $j$ we have $Z'_j=\max\{0,Z_j\}$ and $(Y_s)_j=(1-s)D_j\ge 0$, so the positive part increases by at most $sD_j\le s\eta$. Since $w_i\le 5$ and $\pi=1-s$, we conclude
\[
 L(Y_s)\le(1-ks)L(D)+5s\eta,\qquad k=\min(1,\beta)/5.
\]
This decrease is proportional to $L(D)$, and $L(D)$ is at least $\mu-e$. Thus if $\eta$ is sufficiently small, namely $5\eta<k(\mu-e)/2$, then $L(Y_s)<L(D)$ for $0<s\le e/2$, and for $s=e/2$ the decrease is at least $k(\mu-e)e/4$. Finally decrease the $j$ coordinate linearly to 0, keeping the other $n-1$ coordinates constant. This stays in $B$ since $j$ is low, ends in $T$, and moves a distance at most $\eta$ in sup norm. By uniform continuity of $L$ on the compact set $B$, we can decrease $\eta$ further if necessary to ensure that along this last segment $L$ changes by less than half the previous decrease. This establishes the estimate with $\delta=k(\mu-e)e/8$.

\Needspace{9\baselineskip}
\section{Why the error cannot keep decreasing}
At a minimum of $L$ over $B$, an active equilibrium step would give $L$ an even smaller value. That alone is not a contradiction. If all coordinates of $D$ are positive, each player strictly prefers to wait given that all others wait, so the idle step leaves the players at $D$.

Consider a path from such a minimum to a point in $T$, where one or more players are willing to quit immediately. As we vary the continuation payoffs along such a path, equilibria may come and go. We want to track the sets of payoffs that the various equilibria can reach.

\subsection{Grouping equilibria by their payoffs}
If $L(D)<a$, every Nash output $Y$ satisfies $L(Y)<a$. Yet
$D$ and $Y$ can lie in different connected components of the strict
sublevel $\{L<a\}$. We track each component separately.

All boundaries and open sets in return space are relative to $B$. This matters if a positive floor $a_i=1$ reduces an interval to a point. Since $B$ is convex, its open subsets are locally path connected. Each component of $\{L<a\}$ is therefore open and path connected. Its boundary lies in $\{L=a\}$, so the minimum of $L$ on its compact closure is attained in the component itself.

\lead{Degree.}
The projection from the graph of Nash equilibria onto the space of games is studied by \citet[Theorem~1, 1021]{kohlbergmertens1986}. Their approach is adapted to quitting games by \citet[\S3.2, 186]{Simon2012}. Here we keep the continuation payoffs $D$ fixed and group the equilibria according to the component in which their payoffs lie.\footnote{See \citet[Theorem~1, 205]{demichelisgermano2000} for a result relating the index of a component of zeros to the local degrees of components of Nash equilibria contained in it.}

Let $q:\mathbb R^n\to[0,1]^n$ be coordinatewise projection
onto $[0,1]^n$. For each $D\in B$, the zeros in $(-1,2)^n$ of
\[
 f_D(z)=z-q\bigl(q(z)+Q(q(z))-W(D,q(z))\bigr),
\]
called \emph{roots}, correspond precisely to the Nash equilibria of the one-date game with continuation payoffs $D$. Indeed, any root must lie in the cube, and then by the definition of the projection, for each player, $p_i=1$ if the player gains by quitting, $p_i=0$ if the player loses by quitting, and a player who mixes must be indifferent.

All our uses of Brouwer degree are in $\mathbb R^n$ and we work modulo two. So for a map on a bounded open set with no roots on its boundary, the degree is zero or one. Degree one implies that a root exists, but degree zero does not preclude roots. The degrees of a map over disjoint open sets add modulo two, and the degree is unchanged under continuous deformation of the map, provided no root ever lies on the boundary.\footnote{Degree was introduced by \citet[pp.~97--99]{brouwer1911}. We use existence, normalisation, homotopy invariance and additivity with excision, that is, properties 1 to 4 in \citet[\S3.1, 13]{Degree}. Proofs are given by \citet[Proposition~IV.2.4 and Corollary~IV.2.5]{Outerelo}.}

\Needspace{6\baselineskip}
Any constant vector in $[0,1]^n$ can be reached by linearly deforming the projected term of $f_D$, in such a way that no root leaves $[0,1]^n\subset(-1,2)^n$. By normalisation the degree of the corresponding translation of the identity is 1, so by homotopy invariance the total degree of $f_D$ over $(-1,2)^n$ is 1. In particular there is always at least one Nash equilibrium. Furthermore, if $D\in B$ is strictly positive then $Q_i(0)-W_i(D,0)=-D_i<0$ for all $i\in I$, so there is a common small ball about $0\in\mathbb R^n$ on which $f_{D'}(z)=z$ for all $D'$ sufficiently close to $D$. Thus the idle root is isolated and has degree 1.

It follows that the active roots together have degree 0 at such a $D$. However there may well be a component of payoffs such that the set of roots with payoffs in that component has degree 1, and similarly for another component. Adding the two degrees modulo 2 would lose the information we need.

\lead{Stability.} We show first why we can follow degrees corresponding to individual components of payoffs, and then why we can do so for all components simultaneously. In the following lemma we write $Y(D,Z_0)$ for the set of all outputs $Y(D,z)$ with $z\in Z_0$.

\begin{stable} Let $D_0\in B$, let $\Omega\subset(-1,2)^n$ be open with
no root of $f_D$ on $\partial\Omega$ for $D$ near $D_0$, and let
$Z_0=\{z\in\Omega:f_{D_0}(z)=0\}$.
\begin{enumerate}
\item[(i)] If $O\subset B$ is open and $Y(D_0,Z_0)\cap\partial O=\varnothing$,
then the degree of roots of $f_D$ in $\Omega$ with output in $O$ is constant
for $D$ near $D_0$.
\item[(ii)] If $\mathcal G$ is a family of pairwise disjoint open subsets of
$B$ covering $Y(D_0,Z_0)$, then the entire vector of degrees
$(\deg_{\Omega,G}(D))_{G\in\mathcal G}$ of roots in $\Omega$ with output in
$G$ is constant for $D$ near $D_0$.
\end{enumerate}
\end{stable}

\begin{proof} (i) Since $Z_0$ is compact and $Y(D_0,Z_0)$ does not intersect $\partial O$, the set $G_O=\{z\in Z_0: Y(D_0,z)\in O\}$ is also compact, and so is contained in some open set $N$ whose closure is contained in $\Omega$ and does not intersect $Z_0\setminus G_O$. For $D$ sufficiently close to $D_0$ there will then be no roots of $f_D$ on $\partial N$, all roots in $N$ will have output in $O$, and no roots in $\Omega\setminus N$ will have output in $O$. Otherwise a sequence of roots violating this condition would have a subsequence converging to some root in $Z_0$, which would lie off $\partial N$ and whose output would lie off $\partial O$. Far enough along this subsequence, membership in $N$ and membership of the output in $O$ would therefore agree. By homotopy invariance applied to $N$ along short line segments in $B$ we obtain (i).

(ii) Since $Y(D_0,Z_0)$ is compact, there are finitely many
$G_1,\ldots,G_m\in\mathcal G$ covering $Y(D_0,Z_0)$.  For all $D$ sufficiently close
to $D_0$, all roots of $f_D$ in $\Omega$ will map into the open set
$G_1\cup\cdots\cup G_m$ (otherwise there would be a sequence of roots
converging to a point in $Z_0$ mapping outside this union). So all
other $G\in\mathcal G$ have degree 0 near $D_0$, and applying (i) to
each $G_1,\ldots,G_m$ (whose boundaries miss $\bigcup\mathcal G$) gives (ii).
\end{proof}

\Needspace{4\baselineskip}
For $C,H$ components of $\{L<a\}$, define $I(C,H)$ to be the degree of the set of all roots at $D\in C$ with output in $H$. For $D\in C$, every Nash output satisfies $L(Y)\le L(D)<a$, so no output can lie on $\partial H\subset\{L=a\}$. Applying Lemma~S(i) with $\Omega=(-1,2)^n$ shows that $I(C,H)$ does not depend on $D\in C$.

We are interested in the degree $I(C,C)$ mainly because
if it is 1, then every point in $C$ has at least one equilibrium
with payoff in $C$.  At a minimum in $C$ this can only be the
idle equilibrium.

\begin{away} If $I(C,C)=1$ and $m$ minimises $L$ on $C$, then
$m_i>\eta$ for all $i$.

\end{away}
\begin{proof} If any coordinate of $m$ is negative then idle is not a
root, so all roots are active and hence have value less
than $\min_C L$, so are not in $C$. So $I(C,C)=0$, a contradiction.  If $m\ge 0$ and
$\min_i m_i\le\eta$ then by the boundary estimate there is a path
starting at $m$ with all values less than $L(m)<a$ after leaving $m$, and hence,
by connectedness, staying in $C$, so $m$ is not a minimum.\end{proof}

\subsection{Choosing the component and the level}
Thus we require a component containing a point of $T$ such that the degree of the set of roots with payoffs in that component is 1. Various smaller components of this kind must then be ruled out. There may be infinitely many components as the level varies, so there may be no smallest component by inclusion. However we can minimise the number of sets in some fixed finite cover intersected by the component.

By uniform continuity of $L$ we can cover $B$ with finitely many
convex sets on each of which $L$ varies by less than $\delta$. Consider
all components $V$ of strict sublevels $\{L<a\}$
intersecting $T$ with $I(V,V)=1$.  By total degree 1, $B$ itself (for
$a>\max_B L$) is such a component, since $T\ne\varnothing$ (some
player is low).  Choose such a $V$ intersecting as few cover sets as
possible.  Write $V$ as a component of $\{L<a\}$, and let $v\in V$ minimise
$L$ over $V$, so $\min_i v_i>\eta$ by Lemma~A.

How large must $L$ get on a path from $v$ to $T$? For each continuous
$\gamma:[0,1]\to V$ with $\gamma(0)=v$, $\gamma(1)\in T$, take its maximum value, and let
\[
 b=\inf_{\gamma}\max_{0\le t\le1}L(\gamma(t)),
 \qquad K_b=V\cap\{L\le b\}.
\]
There is at least one such path, and its image is compact, so $b<a$.
Thus $K_b$ does not meet $\partial_B V\subset\{L=a\}$ and is compact.
Also every path from $v$ to $T$ in $V$ must pass through some point
$x$ with all coordinates positive and $\min_i x_i\le\eta$. The
path given by the boundary estimate starting from $x$ stays in
$\{L<a\}$, and hence in $V$, so $L(x)-\delta\ge L(v)$, so $b\ge
L(v)+\delta$.

Each cover set containing $v$ has $L$ varying by less than $\delta$,
and $L(v)+\delta\le b$, so by convexity each such set is contained in
$\{L<b\}$, and hence in the component $C_0$ of $\{L<b\}$ containing
$v$.  If $C_0$ intersected $T$ there would be a path in $C_0$ with
maximum value strictly less than $b$.  So $C_0$ does not intersect
$T$.  Also all other components below $b$ in $V$ miss the cover
sets containing $v$, so intersect strictly fewer cover sets than $V$.

\subsection{What happens at the critical level?}
By definition, every path from $v$ to $T$ in $V$ attains a maximum
value at least $b$.  We want to show using degree that there is a
neighbourhood of $v$ not intersecting $T$, whose boundary lies in $V$
at every point of which the error is strictly greater than $b$. One such boundary
will then suffice for all paths.  Figure~\ref{fig:crossing} shows why this gives a contradiction.

Let $\mathcal H$ be the set of components of $\{L<b\}$ in $V$, and put
$\mathcal G=\mathcal H\cup\bigl\{\{L<b\}\setminus\overline V\bigr\}$, a
pairwise disjoint open cover of $\{L<b\}$ (since $\partial_B V\subset\{L=a\}$
and $b<a$).
At level $b$ the idle output may lie at level $b$ itself, outside
all of these open sets. Every active root still has its output
strictly below $b$. For this reason we remove the idle root before
applying Lemma~S.

At any strictly positive $x\in K_b$, let $\Omega$ omit from
$(-1,2)^n$ a closed ball around $0$ on which $f_D$ is the identity for $D$
near $x$. By Lemma~S(ii) the degrees of the remaining roots, grouped
according to their outputs, are locally constant on the strictly
positive part $K_b^+$ of $K_b$. Define
\[
 F=\{x\in K_b^+ : \deg_{\Omega,H}(x)=0
                   \text{ for every } H\in\mathcal H\}.
\]
Excision makes these degrees independent of the choice of a
sufficiently small ball. Points of $F$ may still carry active roots.
What matters is that their degree vanishes separately for each
component inside $V$. At $v$, every
active output lies below $\min_V L$ and hence outside $V$, so $v\in F$.

If $C\in\mathcal H$ intersects $F$ at $x$, then at $x$ idle contributes 1 to
$I(C,C)$ and all active roots contribute 0, so $I(C,C)=1$. Such
$C$ does not intersect $T$.  We have already seen this for $C_0$.  Any
other such $C$ intersecting $T$ would qualify in place of $V$ and
miss all cover sets containing $v$, contradicting minimality of $V$.

\lead{Keeping $F$ away from $T$.} We show $F$ does not intersect
$\{D\in B:\min_i D_i\le\eta\}$.  Suppose $x\in F$ and $\min_i x_i\le\eta$.
By the boundary estimate there is a path from $x$ to $T$ with
maximum value strictly less than $L(x)\le b$ after leaving $x$. The
part of the path after $x$ is connected, so lies in a single
$C\in\mathcal H$.  Its initial points are strictly positive and so
belong to $F$ by local constancy.  Thus $C$ intersects $F$.  But the
path ends in $C\cap T$, a contradiction.

By local constancy $F$ is open and closed in $K_b^+$. Since $F$
is kept away from $T$, it is open and
closed in all of $K_b$.  In particular $F$ and $K_b\setminus F$ are
disjoint compact sets.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
  panel/.style={anchor=west,font=\sffamily\bfseries\footnotesize},
  curve/.style={draw=accent,line width=1.1pt},
  dotmark/.style={fill=accent,draw=white,line width=.45pt},
  axis/.style={black!65,thin,-{Stealth[length=1.6mm]}}]
\node[panel] at (-.08,3.98) {A\quad A path in $V$};
\node[panel] at (6.12,3.98) {B\quad Error along the path};
\fill[boxbg] (4.72,.35) rectangle (5.66,3.51);
\draw[black!50] (4.72,.35)--(4.72,3.51);
\draw[black!55,rounded corners=1pt] (0,.35) rectangle (5.66,3.51);
\node at (.3,3.20) {$V$};
\node at (5.18,3.15) {$T$};
\draw[fill=statusbg,draw=accent,densely dashed,line width=.85pt]
 (3.20,1.63) .. controls (3.20,2.50) and (2.60,3.12) .. (1.65,3.12)
 .. controls (.78,3.12) and (.33,2.52) .. (.33,1.76)
 .. controls (.33,1.04) and (1.08,.72) .. (1.92,.72)
 .. controls (2.65,.72) and (3.20,1.09) .. cycle;
\draw[fill=accent!17,draw=accent!80,line width=.6pt]
 (2.40,1.63) .. controls (2.40,2.30) and (2.08,2.62) .. (1.53,2.62)
 .. controls (.98,2.62) and (.76,2.16) .. (.76,1.76)
 .. controls (.76,1.37) and (1.15,1.17) .. (1.76,1.17)
 .. controls (2.2,1.17) and (2.4,1.36) .. cycle;
\node at (1.52,2.28) {$F$};
\node at (2.57,2.47) {$U$};
\node[anchor=west,text=accent] at (3.22,2.84) {$\partial_B U$};
\draw[accent,thin] (3.43,2.66)--(3.05,2.31);
\draw[curve,-{Stealth[length=2mm]}] (1.28,1.63)--(5.27,1.63);
\draw[dotmark] (1.28,1.63) circle (2pt);
\node[above] at (1.28,1.63) {$v$};
\fill (3.20,1.63) circle (1.9pt);
\node[below right,inner sep=2pt] at (3.20,1.63) {$\gamma(t_*)$};
\node[above] at (4.26,1.63) {$\gamma$};
\begin{scope}[shift={(6.67,0)}]
\draw[axis] (0,.35)--(5.04,.35) node[right] {$t$};
\draw[axis] (0,.35)--(0,3.60);
\draw[black!65,densely dashed] (0,1.49)--(4.77,1.49);
\draw[black!65,dash pattern=on 4pt off 2pt] (0,2.37)--(4.77,2.37);
\node[left] at (0,1.49) {$b$};
\node[left] at (0,2.37) {$b_U$};
\draw[black!40,densely dotted] (2.28,.35)--(2.28,2.73);
\draw[curve] (0,.76) .. controls (.58,.76) and (.99,.92) .. (1.33,1.49)
 .. controls (1.63,2.00) and (1.92,2.48) .. (2.28,2.73)
 .. controls (3.19,3.36) and (3.76,2.17) .. (4.77,1.79);
\draw[dotmark] (0,.76) circle (2pt);
\fill (2.28,2.73) circle (1.9pt);
\node[above,text=accent] at (3.00,2.97) {$L(\gamma(t))$};
\node[below] at (0,.35) {$0$};
\node[below] at (2.28,.35) {$t_*$};
\node[below] at (4.77,.35) {$1$};
\end{scope}
\end{tikzpicture}
\caption{Why the separation is impossible. In the drawing
$F\subset U$ and $U$ misses $T$. Every path $\gamma$ from $v$ to $T$
in $V$ crosses the dashed boundary at some $t_*$. Its maximum error
is therefore at least $b_U=\min_{\partial_B U}L$. The same $b_U>b$ works
for every path, although $b$ is the infimum of their maxima.
The drawing is schematic. We do not assume that any path attains the infimum.}
\label{fig:crossing}
\end{figure}

\lead{The contradiction.} Let $U$ be a small relative neighbourhood of $F$ in $B$ whose closure lies in $V$ and does not intersect $T$ or $K_b\setminus F$. Then $\partial_B U$ is compact and contained in $V\setminus K_b$. Every path from $v$ to $T$ in $V$ must leave $U$, and so cross $\partial_B U$. Thus
\[
 \max_t L(\gamma(t))\ \ge\ b_U
     :=\min_{\partial_B U}L\ >\ b.
\]
The strict inequality uses compactness of the boundary. In particular
the lower bound $b_U$ is the same for all paths. Taking the infimum
over $\gamma$ gives $b\ge b_U>b$.
Hence $\mu=0$. Profiles with bounded private dates approaching a minimising
state of $K$ have maximum gain tending to zero. This proves the
bounded-date assertion of Theorem~1 after undoing the normalisation.

\FloatBarrier
\section{From bounded dates to a periodic equilibrium}
We return to the original payoffs.  As noted in section~1, if there
is a stationary equilibrium then it has period 1 and reaches every
date with positive probability.  So we may assume the players draw
independent bounded private dates.  We show that for any positive
integer $k$ it is possible to restrict to at most $k$ dates. One
construction shows the increase in maximum deviation gain is at most
$4nW/k$.  Another replaces $4n$ by $16$, which is useful if
$n>4$.

\subsection{Which dates can we merge?}
For example, suppose two players draw 8 and 9,
and all other players draw later dates.  If 8 and 9 are replaced by
distinct earlier dates, in the same order, then the first quitter is
unchanged.  If both are replaced by date 1, then there is a tie.
Similarly if one of the dates is chosen by a deviator.

Each deviation in the reduced game needs to be compared to some
deviation in the original game.  It is up to us to choose which
original date to take as representative of each block. Taking the
date of maximum total mass ensures this mass does not enter
the estimate of the probability of a new tie.

Let $m(t)$ be the sum over players of the probabilities of planning to
stop at $t$, whether or not play actually reaches that date. These masses sum
to $n$. Order the dates with positive mass and put $\rho=n/k$.
Form consecutive blocks by adding dates to the current block as long
as its total mass minus its largest date mass is at most $\rho$.
Choose a date of maximum mass in each block as its representative.
If adding a date fails, the previous block already has mass greater
than $\rho$, since the new maximum is at least the added mass.
Thus at most $k$ blocks suffice. Replace every private date by its
block number. The new dates remain independent.

\subsection{The cost of a new tie}
Use the same draws of the private dates before and after this replacement.
We compare both prescribed play and play under a unilateral deviation.
For a deviation to a given block, use its representative in the original
game. For a deviation to infinity, wait forever in both games.

If the first quitting coalition changes, the first occupied block
contains two distinct dates. Some player $j$ in that block therefore
drew a date other than its representative, and at least one other
player occupies the same block. For each block $B$ let $b_j(B)$ be the
probability of such a nonrepresentative draw by $j$ in $B$, irrespective
of the other players. Then $\sum_j b_j(B)\le\rho$ in both comparisons,
since a fixed deviator contributes zero.

Define $T_{-j}$ to be the first block occupied by some player other
than $j$, or $\infty$ if no such block exists. Fix the draws for
the moment.  Suppose the first three occupied blocks are 2, 5 and 8.
If we delete any player other than the sole occupant (if any) of
block 2, then block 2 remains the first occupied block. Deleting
the sole occupant of block 2 leaves block 5 as the first occupied
block.  No single deletion can leave block 8 as the first occupied block.
So in general the set of finite values of $T_{-j}$ on a given draw
consists of at most 2 blocks.

For each $j$ the event that $j$ draws a date in $B$ not representative of
its block is independent of $T_{-j}$.  So the probability
of a changed coalition is at most
\[
 \sum_B\sum_j b_j(B)\Pr(T_{-j}=B)
 \le \rho\sum_B\max_j\Pr(T_{-j}=B)\le 2\rho.
\]
Indeed for each block $B$, the maximum is at most the probability
that $T_{-j}=B$ for some $j$.  Summing these probabilities counts,
in expectation, the number of distinct finite values of $T_{-j}$
on one draw.

At least one opponent has a bounded date, even if one player deviates. So
each comparison costs at most $2W\rho$ in expected payoff. A
deviation after the last block is equivalent to waiting for ever.
Averaging over intended dates gives a bound of $4W\rho$ on the
increase in maximum gain from arbitrary behavioural deviations.

\subsection{A bound independent of the number of players}
The above charges a total mass of $n$ to the various dates.
However, no deviation by one player can expose a private date later than the
second earliest.  So we can reduce the
cost of merging to $16W/k$, independent of $n$.

\lead{Two independent draws.}
For each player $j$ write the private date as $\tau_j=\min(X_j,Y_j)$, where all $2n$
variables are independent and
\[
 \Pr(X_j\ge t)=\Pr(Y_j\ge t)=\sqrt{\Pr(\tau_j\ge t)}.
\]
These are survival functions of bounded dates, and their product is
the original survival probability.  We can use the two samples
to bound the probability of a new tie. If two players stop
in the first occupied block, then with probability one half their
stops come from different samples, using a fair coin to decide
ties.  In that case both samples start in the same block. So we can
multiply probabilities instead of summing over pairs of players.

Let $X_{(1)},X_{(2)}$ be the two smallest dates in the first sample,
counting ties with multiplicity.  Assign date $t$ mass
\[
 w(t)=\Pr(X_{(1)}=t)+\Pr(X_{(2)}=t).
\]
The total mass is 2.  If we delete any one player then the smallest
remaining date in the sample is still one of these two dates.

\lead{Choosing the blocks.}
Set $\rho=4/k$.  Group the dates in the union of the supports of the
original distributions, in increasing order, into consecutive
blocks of total mass at most $\rho$.  Take as long a block as
possible next, leaving any date of mass greater than $\rho$ in a
block on its own.  So any two consecutive blocks have total mass
strictly greater than $\rho$.  If there were $k+1$ blocks, then
pairing the first with the second, third with fourth and so on
would give at least $k/2$ disjoint pairs, with total mass
strictly greater than 2.  So there are at most $k$ blocks.

\lead{Two players in the first block.}
Consider either all players or all but one. Let $J$ be this set,
and define $q_B$ to be the probability that $\min_{j\in J}X_j$ lies
in block $B$.  Then $q_B\le\sum_{t\in B}w(t)$ and $\sum_B q_B=1$.
Let $E_B$ be the event that the first occupied block among the
dates $(\tau_j)_{j\in J}$ is $B$, and that at least two players in
$J$ have their dates in this block.  We claim that
\[
 \Pr(E_B)\le 2q_B^2.
\]
Indeed mark each $\tau_j$ with the draw supplying the minimum,
tossing a separate fair coin to decide ties.  Then, conditional on all the
dates $\tau_j$, the marks are independent fair coins,
by symmetry.  On $E_B$ select the two players with smallest index
among those in $J$ with dates in $B$. With probability one half
they will have different marks.  Then the first occupied block in
each sample is $B$.  Since the two samples are independent, the
probability of this last event is $q_B^2$.

\lead{The probability of a new tie.}
Under prescribed play set $J=I$.  A change of outcome requires two
players in the first occupied block.  A block consisting of only one
date cannot cause a change.  All other blocks have $q_B\le\rho$, so
the probability of a change is at most
$\sum_{B:\,q_B\le\rho}2q_B^2\le 2\rho$.

For a deviation to block $D$ select any representative date in $D$
in the original set of dates.  Set $J$ to be the opponents and
recompute the $q_B$ for this set.  As above, the probability of a
change before block $D$ is at most $2\rho\sum_{B<D}q_B$. At block
$D$ only one opponent can cause a new tie. If $D$ contains several
dates then the probability that the opponents first stop there is
\[
 \left(\sum_{B\ge D}q_B\right)^2-
 \left(\sum_{B>D}q_B\right)^2
 \le 2\rho\sum_{B\ge D}q_B,
\]
since $q_D\le\rho$.  If $D$ consists of one date then no change of
outcome can occur there.  So the two bounds add to at most $2\rho$.
For a deviation to infinity, only the first bound is required,
summed over all blocks.

So both the prescribed and the deviation payoffs can vary by no more than $2W\rho$ as a result. So the increase in maximum gain is at most $4W\rho=16W/k$. We may therefore take the minimum of this and $4nW/k$.

\subsection{Making every repetition reachable}
\citet[Example~2, 272]{SV01} show how repeating a finite
segment of an $\varepsilon$-equilibrium can destroy the equilibrium
bound. Here even a deviator cannot reach the second repetition
before we perturb the strategies.

Set $k=\lfloor B_n W/\varepsilon\rfloor+1$.  By section~3 we can find a bounded profile with maximum gain less than $\varepsilon-B_n W/k$. Merge the dates of this profile, and repeat the resulting sequence of conditional probabilities of quitting from date 1 onwards. Complete this sequence arbitrarily once a player's private survival probability reaches zero. Even if one player deviates unilaterally, the other players will all stop within the first repetition.

At this stage repeating has no effect on the players' behaviour. To give every repetition positive probability, perturb all the rates to lie in $(0,1)$, and repeat this perturbed sequence. Use common independent uniform $(0,1)$ random variables to determine whether each player stops on each date in the first repetition, and use the same planned date for a deviating player. A player's decision on any date can only be altered if the value of the player's uniform random variable lies between the old and new probabilities of quitting. So summing over players and dates bounds the probability that any player acts differently on any date, uniformly with respect to the date of deviation. If no player acts differently then the outcome is predetermined. Since all payoffs are bounded, and there is a positive amount to spare in the bound on maximum gain, such a perturbation is permissible. Hence every repetition can occur with positive probability. This completes the proof of Theorem~1.

\lead{How many dates suffice?}
If all payoffs lie in $[0,1]$ then $W\le1$. So taking $\varepsilon=0.01$ the two constructions give the following upper bounds for the minimum period length:
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Players & Sections 4.1--4.2 & Section 4.3\\
$n$ & $400n+1$ & $1\,601$\\
\midrule
$4$      & $1\,601$    & $1\,601$\\
$10$     & $4\,001$    & $1\,601$\\
$100$    & $40\,001$   & $1\,601$\\
$1\,000$ & $400\,001$  & $1\,601$\\
\bottomrule
\end{tabular}
\end{center}
For the first construction we count a date for each player, and for the second only the first two dates in each sample. With 1000 players, removing one leaves at least one of the two earliest dates remaining. Of course much smaller numbers of dates may suffice for particular games.

\Needspace{19\baselineskip}
\section{A lower bound on the shortest period}
It remains to establish the lower bound of Theorem~2. We first construct a cyclic 3-player game with the property that if the period length were too short then the sum of the players' payoffs would exceed what the game can pay. We then show that this argument is not invalidated by the presence of additional players.

\Needspace{14\baselineskip}
\subsection{A cyclic game}
Fix $0<d\le1/2$, and interpret all subscripts cyclically mod 3. The payoffs corresponding to each of the 8 possible outcomes, as $i$ ranges over the 3 original players, are given in the table below:
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
First quitters & $i$ & $i+1$ & $i-1$\\
\midrule
$\{i\}$      & $0$ & $2d$ & $-d$\\
$\{i,i+1\}$  & $1$ & $-1$ & $d$\\
All three     & $0$ & $0$ & $0$\\
Nobody ever quits & $-d$ & $-d$ & $-d$\\
\bottomrule
\end{tabular}
\end{center}

The singleton payoffs follow the cycle in \citet[pp.~305--306]{FTV97}
and \citet[Fig.~1, 293]{Solan2001}. In cyclic order their
$(1,3,0)$ becomes $(0,2d,-d)$ after subtracting one from each
entry and multiplying by $d$. We change the payoffs for simultaneous
quits.

The two players who quit together receive opposite payoffs of size one, and all other payoffs are of order $d$. Quitting on any date gains one from a tie with the next player alone and loses one from a tie with the previous player alone, so only the difference of the probabilities of these two events is relevant. Continuing to infinity yields only payoffs of order $d$. So we can bound from above the probability of a stop within a short period by comparing these two deviations.

\subsection{The other players}
Since the constant in the lower bound is independent of $n$, it must allow for one player deviating so as to reach the remaining $n-3$ players much more frequently than prescribed play would, so we want all these players to remain in the game when calculating deviation payoffs.

Each additional player receives $-1$ on joining the first quitting coalition, and 0 otherwise. If at least one of the original 3 players quits, we use the table above for their payoffs, ignoring any additional players who may also quit. If only additional players quit, each of the original 3 receives $d$. We do not alter the payoffs for continuing to infinity. Thus an original player's payoff from quitting on any date is unaffected by the actions of the additional players on that date. If only additional players quit, an original player who waits receives $d$, which exceeds $d/2$, the mean value relevant below.

Fix $0<\varepsilon\le1/(2000n)$ and set $d=200\varepsilon$, $\alpha=1/100$.  Then all payoffs lie in $[-1,1]$.  Transform each payoff $v$ to $(v+1)/2$, so that we have a game with all payoffs in the unit cube. In original units, any $\varepsilon$-equilibrium must then have maximum gain at most $2\varepsilon=\alpha d$.

Suppose we have such an equilibrium with period length $\ell$ such that $d\ell\le10^{-4}$. Each additional player can ensure a payoff of 0 by continuing to infinity. So under prescribed behaviour the probability that one or more additional players join the first stop is at most $2(n-3)\varepsilon\le0.001$. Let $y_i$ be original player $i$'s expected payoff divided by $d$. Their scaled total is at most one, except on an exclusive stop by additional players (when only additional players stop), in which case it is three. Each original player can ensure a payoff of at least $-1$ (in units of $d$) by continuing to infinity. So
\[
 \sum_{i=1}^3 y_i\le1.002,\qquad -1-\alpha\le y_i\le3.022.
\]

\subsection{Quitting at a chosen date or waiting forever}
Set $e_t=1-\prod_{j=4}^n(1-u_j(t))$, the probability that one or more additional players quits if date $t$ is reached. For $n=3$ we interpret the empty product as 1, so $e_t=0$. So the original 3 players may regard the collection of additional players as a single independent source of stops with these probabilities of quitting, with the same period.

For any original player $i$ write $a_t=u_{i+1}(t)$, $b_t=u_{i-1}(t)$. Let $U_i(t)$ be the probability that no other player, including the additional players, has quit before date $t$ if $i$ continues to infinity. So if $i$ quits on date $t$, $i$ expects $a_t-b_t$ conditional on reaching that date, and at least $-d$ if an opponent stops earlier. So a deviation to quit on date $t$ gives
\begin{equation}
 U_i(t)(a_t-b_t)\le d\bigl(y_i+\alpha+1-U_i(t)\bigr).
\end{equation}
Note that only the equilibrium condition from date 1 has been used here.

Suppose for a moment that $a_t=b_t$ at all dates. Then conditional on exactly one of these two opponents quitting, the waiting player expects either $2d$ or $-d$ with equal probabilities. If any other combination of opponents quits, the waiting player expects $d$. So if it is certain that some opponent will eventually quit, continuing to infinity gives an expected payoff of at least $d/2$. But some original player must have $y_i\le0.334$.  We now use (4) to determine how much an imbalance between the rates can cost that player.

Write $z_t=e_t(1-a_t)(1-b_t)$, the conditional probability of an exclusive stop by the additional players. Then the total probability of an opponent quitting at this date, and the scaled contribution to the payoff from continuing to infinity, are respectively
\[
 H_t=a_t+b_t-a_tb_t+z_t,\qquad
 A_t=2b_t-a_t+z_t.
\]
Here $2b_t-a_t=2b_t(1-a_t)-a_t(1-b_t)+a_tb_t$.  So $A_t=H_t/2+(a_tb_t+z_t)/2-3(a_t-b_t)/2$.  Set $h_i=\sum_{t=1}^\ell U_i(t)H_t$, the probability that some opponent quits within one period. If $h_i>0$ then by geometric repetition the scaled expected payoff to continuing to infinity is $\sum_{t=1}^\ell U_i(t)A_t/h_i$. This is at most $y_i+\alpha$.  So from (4)
\[
 (1/2-y_i-\alpha)h_i\le(3/2)d\ell(y_i+\alpha+1).
\]
This is also true if $h_i=0$.  Choose $i$ such that $y_i\le0.334$.  Since $(3/2)(0.334+0.01+1)/(0.5-0.334-0.01)<13$, it follows that $h_i\le13d\ell\le0.0013$.

\lead{All rate sums are small.}
Set $s_j=\sum_{t=1}^\ell u_j(t)$ for $j=1,2,3$, and $s_0=\sum_{t=1}^\ell e_t$, $s=\sum_{j=0}^3 s_j$. Then by the product formula for the probability of survival we have
\[
 s_{i+1}+s_{i-1}+s_0\le-\log(1-h_i)<0.0014.
\]
Apply (4) to $j=i-1$, whose next player is $i$. Summing gives
\[
 \sum_{t=1}^\ell U_j(t)u_i(t)
 \le s_{i+1}+4.032d\ell<0.0019.
\]
Each term on the left is the probability that $i$ plans to quit on date $t$ times the probability that neither $i+1$ nor any additional player has quit before date $t$. This latter probability is at least $1-0.0014$.  So the probability that $i$ plans to quit within one period is less than $0.002$, and hence $s_i\le-\log(1-0.002)<0.0021$. Thus $s<0.004$.  Of course $s>0$ since otherwise a player could gain $d$ by deviating to quit alone.

\subsection{Why the payoffs cannot add up}
Set $x_j=s_j/s$ for $j=0,1,2,3$ and put
\[
 g_i=2x_{i-1}-x_{i+1}+x_0,\qquad
 m=\min_{1\le i\le3}x_i.
\]
Subscripts $i\pm1$ continue to be interpreted cyclically mod 3, over the original three players only. If a single source of stops were drawn with probabilities $x_j$, then player $i$ would receive a scaled expected payoff of $g_i$. Continuing to infinity removes player $i$ from this draw. So dividing a positive $g_i$ by the opponents' share $1-x_i$ increases it if $x_i>0$. If $g_i$ is negative then player $i$ can deviate to quit on some fixed date instead. We claim that
\begin{equation}
 y_i\ge(1+m)\max(g_i,0)-2s-\alpha.
\end{equation}

If $g_i\le0$ then $s_{i+1}\ge s_{i-1}$, so some date has $a_t\ge b_t$. At that date (4) gives $y_i\ge-s-\alpha$ since $1-U_i(t)\le s$.

If $g_i>0$ then $h_i>0$.  Since $1-U_i(t)\le h_i$, replacing $2b_t$ by $2U_i(t)b_t$ decreases the sum by at most $2h_i b_t$. Also $U_i(t)(1-a_t)(1-b_t)\ge1-h_i$, since this event holds whenever no opponent quits within the whole period. So $U_i(t)z_t\ge(1-h_i)e_t$. Continuing to infinity gives
\[
 h_i(y_i+\alpha)\ge\sum_{t=1}^\ell U_i(t)A_t
 \ge sg_i-h_i(2s_{i-1}+s_0)\ge sg_i-2h_i s.
\]
Now $h_i\le s(1-x_i)$ and $1/(1-x_i)\ge1+m$ establish (5).

Set $D=\sum_{i=1}^3\max(-g_i,0)$.  Then $\sum_{i=1}^3 g_i=1+2x_0$.  Starting with one coordinate equal to $m$, and using $x_{i+1}\le2x_{i-1}+x_0+D$ twice, we see that the other two original coordinates are at most $2m+x_0+D$ and $4m+3x_0+3D$. Adding all four shares gives $1\le7m+5x_0+4D$.  So
\[
 (1+m)(1+2x_0+D)\ge1+m+2x_0+D\ge1+1/7.
\]
Summing (5) gives $\sum_{i=1}^3 y_i\ge1+1/7-3(2s+\alpha)>1.002$, a contradiction. So $d\ell>10^{-4}$.  Substituting $d=200\varepsilon$ completes the proof of Theorem~2.

\section{Consequences}

\subsection{One profile for many evaluations}
\citet[p.~54]{MN81} proved that every finite two-player zero-sum stochastic game has a uniform value. A uniform $\varepsilon$-equilibrium is a single profile that is an $\varepsilon$-equilibrium for the average payoff over every sufficiently large number of stages and for the discounted payoff at every sufficiently small discount parameter \citep[Definition~9.3, 129]{Solan2022}.

In quitting games \citet[Proposition~2.13]{SV01} show that an $\varepsilon$-equilibrium works for all sufficiently long averages at any tolerance $\varepsilon'>\varepsilon$. Their terminal payoff starts one stage after the stop. We count the stopping date itself and give an explicit bound on the weights.

In an average over $T\ge10$ stages, a stop at date ten leaves only nine
stages at which the payoff can differ from the final payoff. If the
date of the first stop is bounded even when one player deviates,
the same comparison applies to both sides of the equilibrium
inequality.

Give player $i$ the stage payoff $r_i(\varnothing)$ before absorption
and $r_i(S)$ from the absorbing date onwards, as in the uniformity
argument of \citet[Appendix~B, 78]{Degree}. For a sequence of
nonnegative weights $\theta=(\theta_t)_{t\ge1}$ summing to one, evaluate
the stream by its $\theta$-weighted mean. Let $M$ be the largest
within-player payoff range including the empty outcome. If $M=0$
every profile is an exact equilibrium for every evaluation.

\begin{corollary}[Uniformity]
Suppose $M>0$ and let $k$ be a positive integer with
$g=\varepsilon-B_n W/k>0$. One independent profile of period at most $k$
is an $\varepsilon$-equilibrium both for the original game and for every
evaluation with
\[
 \sup_t\theta_t\le \frac{g}{4M(k+1)}.
\]
Every repetition can be reached with positive probability.
\end{corollary}

\begin{proof}
For a play absorbing at $\tau$, the change in payoff is at most
$M(\tau-1)\sup_t\theta_t$. In the bounded case of Theorem~1 start with
gain less than $g/4$ before merging dates. The repeated profile of
Section~4 then has gain less than $\varepsilon-3g/4$ and absorbs by
date $k$ even against a deviation. Changing the evaluation costs at
most $2Mk\sup_t\theta_t\le g/2$ in gain. The final perturbation in
Section~4 costs less than $g/4$ simultaneously for all evaluations,
since the coupling bounds changes of the entire payoff stream.

If it is optimal to continue to infinity in the stationary case then of course this remains optimal. So suppose only one player quits with positive probability. Then an opponent cannot prevent absorption.  The player who quits can prevent absorption by continuing to infinity. So in this case we may take the sole quitter $j$ of section~1 to quit with rate $1/(k+1)$. An opponent can gain at most $W/(k+1)$ in the original game by quitting, since the opponent can only improve on continuing to infinity by tying with $j$. So even if an opponent deviates in this manner, the expected date of absorption is at most $k+1$. The gain under the new evaluation is at most $W/(k+1)+g/2<\varepsilon$. Player $j$ cannot improve in the original game. Under the new evaluation, quitting immediately gives $j$ the best possible stream of payoffs, and waiting until the prescribed quit decreases this by at most $Mk\sup_t\theta_t$.\end{proof}

For a $T$-stage average the largest weight is $1/T$. For geometric
weights $\lambda(1-\lambda)^{t-1}$, with $0<\lambda\le1$, it is
$\lambda$. Thus the same profile works in both games whenever
\[
  \max\{1/T,\lambda\}\le g/(4M(k+1)).
\]
Taking $k=\lfloor2B_n W/\varepsilon\rfloor+1$ gives $g>\varepsilon/2$.
Since $B_n\le16$, for payoffs in $[0,1]$ horizons of order
$1/\varepsilon^2$ suffice uniformly over all games and all numbers
of players.

\subsection{Why the horizon can grow quadratically}
The period is the number of dates in one repetition of the strategy. The horizon is the number of stages over which the average is taken. A strategy may have period one and yet take a very long time to produce a stop.

The zero-sum game given in \citet[\S2.1, 367]{SV02} is used there to show non-existence of an exact equilibrium. We add one to every payoff to player 2, which does not alter any deviation gains. Player 1 wins if exactly one player quits. Player 2 wins if both quit together or both wait forever. Each stage before the first stop pays $(0,1)$.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
First quitters & Player 1 & Player 2\\
\midrule
$\{1\}$ & $1$ & $0$\\
$\{2\}$ & $1$ & $0$\\
$\{1,2\}$ & $0$ & $1$\\
Nobody ever quits & $0$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

The same game appears in \citet[Example~4.4, Fig.~4.3, 59]{Solan2022}. Its discounted values are computed on pages~72--73, and Exercise~9.10 on page~167 asks for stationary uniformly $\varepsilon$-optimal strategies. We ask instead how long one must average for a single profile to be an $\varepsilon$-equilibrium with respect to that average and all longer ones.

In the original game, player 2 can try to guess player 1's date. To make a correct guess unlikely, player 1 must spread the probability of quitting over many dates. When payoffs are averaged, player 2 can profit from the resulting delay simply by waiting.

\Needspace{10\baselineskip}
\begin{theorem}[Patience in a fixed game]\label{thm:patience}
Let $0<\varepsilon\le1/64$. Suppose the same independent profile
is an $\varepsilon$-equilibrium in this game and under either a
$T$-stage average or geometric weights. Write $w=1/T$ or
$w=\lambda$, respectively. Then
\[
 w\le\frac{2}{m}\left(2\varepsilon+\frac1m\right),
 \qquad m=\left\lfloor\frac{1}{64\varepsilon}\right\rfloor.
\]
Conversely, one stationary profile works in the original game and
for every evaluation with $\sup_t\theta_t\le\varepsilon^2$.
\end{theorem}

\begin{proof}
Let $\tau_1,\tau_2$ be the private dates.  By quitting at a finite date $t$ in the original game, player 1 earns $1-\Pr(\tau_2=t)$. This tends to one as $t$ tends to infinity. So in equilibrium player 1 must earn at least $1-\varepsilon$, leaving at most $\varepsilon$ for player 2. By quitting at any fixed finite date $t$, player 2 would earn exactly $\Pr(\tau_1=t)$. Hence
\[
 \Pr(\tau_1=t)\le2\varepsilon,\qquad
 \Pr(\tau_1>8m)\ge1-16m\varepsilon\ge3/4.
\]

\lead{Waiting instead.}
Write $D_j=\sum_{t=1}^j\theta_t$ and let $v$ be player 2's payoff under the second evaluation. By waiting forever, player 2 receives one in each of the first $8m$ stages whenever $\tau_1>8m$. Thus $v\ge3D_{8m}/4-\varepsilon$.

Player 1 can guarantee at least $1/2$ by tossing a fair coin to choose between quitting at date one and quitting at date two. Whatever player 2 does at date one, exactly one player quits there with probability $1/2$. On that event the payoff is $(1,0)$ throughout. All other payoffs to player 1 are nonnegative. Since the stage payoffs sum to one, $v\le1/2+\varepsilon$. Consequently
\[
 \tfrac34 D_{8m}\le\tfrac12+2\varepsilon,\qquad D_{8m}\le3/4.
\]
For an average this implies $T>8m$.  For geometric weights it gives $(1-\lambda)^{8m}\ge1/4$.  In either case each of the first $8m$ weights is at least $w/4$, so $D_{8m}\ge2mw$.

\lead{Stopping earlier.}
Choose $t\le m$ with $\Pr(\tau_2=t)\le1/m$.  By quitting at $t$, player 1 loses at most $mw$ to delay and at most $1/m$ in expectation to a tie. Comparing this deviation with the prescribed payoff $1-v$ gives
\[
 \tfrac32 mw-\varepsilon\le v\le mw+1/m+\varepsilon.
\]
This proves the bound for arbitrary independent profiles.

\lead{A stationary profile.}
We take the profile used by \citet[p.~367]{SV02}, with quit rate $\varepsilon$ for player 1. Player 2 waits forever.  A deviation by player 2 can improve the payoff only on a tie. Quitting earlier forfeits any remaining waiting payoffs.  Each finite date has probability at most $\varepsilon$ under player 1's law. By independence the same bound holds for the probability of a tie under any deviation. Player 2 can therefore gain at most $\varepsilon$ for any evaluation. Player 1 earns one in the original game. Under weights $\theta$ the expected loss before the stop is at most
\[
 \mathbb E[\tau_1-1]\sup_t\theta_t
 =\frac{1-\varepsilon}{\varepsilon}\sup_t\theta_t
 \le\varepsilon
\]
whenever $\sup_t\theta_t\le\varepsilon^2$.
\end{proof}

Suppose one profile works for all $T\ge T_0$. Then it automatically works in the original game. On each play the stage payoffs eventually equal the original payoff, even if nobody ever quits. So by bounded convergence we can let $T$ tend to infinity in the equilibrium inequality for each fixed deviation. The same argument applies to all $0<\lambda\le\lambda_0$ as $\lambda$ tends to zero. Since $m$ has order $1/\varepsilon$, Theorem~\ref{thm:patience} applied at the endpoints gives the sharp orders $1/\varepsilon^2$ for the least sufficient $T_0$ and $\varepsilon^2$ for the largest admissible $\lambda_0$.

\subsection{A finite search for rational data}
The proof in section~3 gives no recipe for finding a profile near a minimising pair. Section~4 still fixes how many dates a search must allow, so only the number of probabilities to try remains to be bounded.

If all payoffs and $\varepsilon>0$ are rational, then the stationary case of section~1 requires only rational comparisons and a sufficiently small positive rational rate. For the bounded case choose $k$ and $g$ as above and merge a profile with gain less than $g/4$. For each player round the first $k-1$ date masses down to the nearest multiple of $1/N$, and put any remainder at date $k$, adding further dates to the support if necessary. Choose an integer $N>4nkW/g$.  Then for each player the probability of drawing a different date under a coupling is at most $(k-1)/N$. So the gain is increased by at most $2nW(k-1)/N<g/2$ if $W>0$, and not at all otherwise. So one of the finitely many profiles on this grid must be a solution. It suffices to test the $k$ dates and infinity for each player. Repeat this profile as in section~4.  Of course this gives no guarantee of efficiency.

\subsection{Several ways to quit}
There may be more than one action available to a player to end the game. That player may then prefer to take an action yielding a lower payoff when quitting alone, if it yields a higher payoff in a tie. We now consider this extension, as discussed by \citet[\S4.2, 452]{SS20}. A different extension allows several continuation options as well as one way to quit. For that model, if the players observe a public random signal, \citet[Theorem~1, 894]{solansolan2021} establish existence, assuming zero payoff before absorption and all terminal payoffs nonnegative.

\begin{corollary}[Several quitting actions]
Suppose each player has one continue action and a finite nonempty set
of quitting actions. An action profile containing a quit ends the game with
payoffs depending on the entire action profile. The periodic existence
bound in Theorem~1 still holds, with $W$ taken over all terminating
action profiles.
\end{corollary}

\begin{proof}
Assume first that each player has a unique best action to take when quitting alone. Normalise the corresponding payoff to 0, denote the column for that action of $j$ by $R^j$, and assume as in section~1 that all absolute payoffs are at most 1. We take each player's quit probabilities in the simplex $P_i=\{p_i\ge0: \sum_a p_{ia}\le1\}$, with the remaining mass corresponding to continuing. In (1) the prescribed payoff averages over all actions, and the response takes the maximum over waiting and the payoff $Q_{ia}(p)$ of each pure quit. Against solo play by $j$ we use
\[
 q_{ij}(u)=\max_a\bigl((1-u)r_i(a\text{ alone})+
                        u r_i(a,j\text{ together})\bigr)
\]
in place of $uJ_{ij}$, with $j$ taking its best solo action. Since $q_{ij}(0)=0$ and $q_{ij}(u)\le u$, the stationary case, floor bounds, (2) and comparison on the boundary all go through unchanged.

The only alteration required is to the bound on the distance from $R^i$. Taking an inferior solo action can alter $i$'s payoff even if all other players continue. But $i$ will only take such an action at equilibrium if there is sufficient probability of a tie to make up for this.

Let $\gamma>0$ be a common lower bound on the amount by which any inferior solo action decreases $i$'s payoff, setting $\gamma=1$ if no such action exists. Write $p_i^*=\sum_a p_{ia}$ and use these total rates in defining $\pi,U_i,h,m_i$. If an inferior action is used at a Nash step, then comparing with the best solo action gives $\gamma U_i\le2m_i$. So the mass of outcomes corresponding to $i$ taking an inferior solo action is at most $2m_i/\gamma$. The first inequality in (3) becomes
\[
 d_i(Y)\le\pi d_i(D)+(2+4/\gamma)m_i.
\]
This is also valid on the boundary segment, where only the best solo action is used. Set $w_i=3+4/\gamma+d_i$.  Multiplying by $U_i=1-m_i$ recovers the second inequality in (3). A player who is the only active player at a Nash step must use the best solo action, so the argument for strictness is unaltered. In the boundary estimate replace the weight bound $5$ throughout by $5+4/\gamma$.

In section~3 take one coordinate for each quitting action, use Euclidean projection onto $\prod_i P_i$, and replace $Q_i-W_i$ by $(Q_{ia}-W_i)_a$. The projection identity states precisely that the prescribed mixture maximises the linear payoff over $P_i$. The total degree is 1 by the same homotopy in the space of all quit coordinates. If the continuation is strictly positive, then all quit advantages at idle are strictly negative, so the projected term still vanishes near idle. The component argument applies unchanged.  In section~4 associate a quitting action with each private date. For either construction retain this action when merging dates, and use the same action on the representative date for a deviation. The two independent draws in section~4.3 refer only to dates. After taking the minimum, draw the action from its conditional distribution given that date. Only a new tie can alter the outcome, so both estimates apply.

Finally break any ties for the best solo action by arbitrarily small changes to the payoffs. Let $k=\lfloor B_n W/\varepsilon\rfloor+1$ in the original game. Changing every payoff by at most $\xi$ changes $W$ by at most $2\xi$, and similarly changes any player's gain from any deviation by at most $2\xi$. So choose $\xi>0$ sufficiently small that $B_n(W+2\xi)/k<\varepsilon-2\xi$. The perturbed game then has a periodic $(\varepsilon-2\xi)$-equilibrium with period at most $k$, which suffices in the original game.
\end{proof}

\Needspace{15\baselineskip}
\section*{Future directions}
\addcontentsline{toc}{section}{Future directions}
Quitting with probability $\varepsilon$ at every date is a period-1 strategy, with expected private quitting date $1/\varepsilon$. In the game of section~6.2 a common $\varepsilon$-equilibrium needs a horizon of order $1/\varepsilon^2$.

\lead{Long periods in a fixed game.}
\citet[Theorem~2.2, 295]{Solan2001} constructs a fixed 3-player game for which the minimum period tends to infinity. At what rate?  The lower bound in section~5 uses a different game for each tolerance. So is there a single game $G$ with $\limsup_{\varepsilon\downarrow0}\varepsilon p_G(\varepsilon)>0$?

\lead{The number of players.}
\citet[\S3, 14--15]{Simon2016} suggested looking for cycles of players who induce one another to quit. Simon expected that a counterexample, if one existed, would need at least six players, and thought eight more promising. Theorem~1 establishes existence for all numbers of players, without classifying such cycles. What is the dependence on the number of players of the maximum minimum period?

Theorem~2 bounds $C_n$ above and away from zero, uniformly in $n\ge3$. Does $\varepsilon P_n(\varepsilon)$ tend to a limit for each $n$? Is $C_n$ the same for all $n\ge3$? There is still dependence on $n$ in the range of tolerances for which the lower bound applies, via the bound $2(n-3)\varepsilon$ of section~5 on the probability of an additional player joining the first stop. So are there $c,\varepsilon_0>0$ with $P_n(\varepsilon)\ge c/\varepsilon$ for all $n\ge3$ and all $0<\varepsilon\le\varepsilon_0$?

\lead{The cost of using a stationary profile.}
For the game in Theorem~\ref{thm:patience}, define $H(\varepsilon)$ to be the smallest $T_0$ such that some independent profile is an $\varepsilon$-equilibrium of all $T$-stage averages, $T\ge T_0$. Define $H_{\mathrm{stat}}(\varepsilon)$ similarly, restricting to stationary profiles.  Each is of order $1/\varepsilon^2$.  Does $H(\varepsilon)/H_{\mathrm{stat}}(\varepsilon)$ tend to one?  How much reduction in horizon length can be achieved by quitting probabilities that vary with the date?

\lead{Finding a profile.}
As described in section~6.3, there is a finite search for a periodic $\varepsilon$-equilibrium. If all data are rational and payoffs lie in $[0,1]$, is there an algorithm computing one in time polynomial in the bit length of the input and $1/\varepsilon$?

\lead{Incentives after a long wait.}
Suppose a particular date is reached with probability one in a thousand. Then a gain of one from deviating at that date adds only a thousandth to the overall gain measured from date one. Can gains following all histories be controlled, so as to prove existence of subgame-perfect equilibrium payoffs for four or more players in the setting of \citet[pp.~5--6]{AKRS26}?

\FloatBarrier

\end{document}